\documentclass[11pt,twoside]{amsart}

\calclayout
\allowdisplaybreaks
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage{amssymb,mathtools,microtype}
\usepackage[colorlinks=true,allcolors=black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Cohomological Finite Generation for Finite Pre-Tannakian Categories},pdfauthor={}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{corollaryB}{Corollary B}
\theoremstyle{remark}

\newtheorem*{example}{Example}

\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\one}{\mathbf{1}}
\newcommand{\N}{\mathfrak N}
\newcommand{\HH}{\underline{H}}
\newcommand{\Tate}{\widehat H}
\newcommand{\sVec}{\mathsf{sVec}}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Dist}{Dist}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\FP}{FPdim}
\DeclareMathOperator{\Ver}{Ver}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\End}{End}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title[Cohomological Finite Generation]{Cohomological Finite Generation for Finite Pre-Tannakian Categories}
\date{20 November 2026}

\begin{document}
\begin{abstract}
Working over an algebraically closed field of characteristic \(p\geq 3\),
we present a proof of the finite generation of the cohomology ring of
an arbitrary finite pre-Tannakian category. In the special case of
Tannakian categories, where Friedlander and Suslin used strict
polynomial functors, our argument follows a different strategy, drawing
on deep properties of the higher Verlinde categories recently established
by Coulembier and Coulembier--Flake. The main idea is to embed a given
finite infinitesimal group scheme in \(\Ver_{p^n}\) into one with a
primitively generated distribution algebra by passing to \(\Ver_{p^r}\)
for some \(r>n\).
\end{abstract}
\maketitle

\section{Introduction}\label{sec:idea}

Fix an algebraically closed field \(k\) of characteristic \(p>2\).
Write \(\C_n=\Ver_{p^n}\) for the higher Verlinde category
\cite{BEO,CoulembierEnvelope}. Let \(G\) be a finite group scheme in
\(\C_n\), so its coordinate algebra \(\mathcal O(G)\) is a finite
commutative Hopf algebra in \(\C_n\). We write \(\Rep_{\C_n}G\) for
the category of finite \(G\)-modules in \(\C_n\). Equivalently, these
are modules over the dual Hopf algebra \(\Dist G=\mathcal O(G)^*\).
For \(M\in\Rep_{\C_n}G\), put
\[
 H^d(G,M)=\Ext^d_{\Rep_{\C_n}G}(\one,M).
\]
The cup product makes \(H(G,\one)=\bigoplus_{d\geq0}H^d(G,\one)\)
a graded algebra and \(H^\bullet(G,M)\) a graded module over it.

\begin{theoremA}
For every \(n\geq1\) and every finite group scheme \(G\) in \(\C_n\),
the cohomology algebra \(H(G,\one)\) is finitely generated over \(k\).
For each \(M\in\Rep_{\C_n}G\), \(H^\bullet(G,M)\) is finitely
generated over \(H(G,\one)\).
\end{theoremA}

Friedlander and Suslin proved finite generation with coefficients for
ordinary finite group schemes \cite{FS}, and Drupieski proved the
corresponding theorem for finite supergroup schemes
\cite[Theorem~5.5.1]{Drupieski}.
Taking \(G\) to be the trivial group in \(\C_n\)
gives the finite generation theorem of Benson and Etingof
\cite[Theorem~1.4]{BE}. Coulembier and Flake's fibre functor theorem
\cite[Theorem~B]{CF} and relative Tannaka reconstruction give the
following consequence of Theorem A. It is the symmetric case in
odd characteristic of the Etingof--Ostrik conjecture
\cite[Conjecture~2.18]{EO}. In characteristic zero, Mastnak, Pevtsova,
Schauenburg and Witherspoon proved the conjecture for a class of
finite-dimensional pointed Hopf algebras with abelian group of
grouplike elements \cite[Theorem~6.3]{MPSW}.

\begin{corollaryB}
Let \(\D\) be a finite symmetric tensor category over \(k\). Then
\(\Ext^\bullet_\D(\one,\one)\) is a finitely generated \(k\)-algebra
and \(\Ext^\bullet_\D(\one,M)\) is finite over it for every \(M\in\D\).
\end{corollaryB}

Suppose first that \(G\) is connected. One could try to proceed by
induction on \(G\), choosing a normal subgroup \(H\) whose cohomology
is known. Even then one has to find enough classes of \(H\) that
extend to \(G\). This suggests looking for an embedding \(G\subseteq K\)
for which we can construct the classes on \(K\) to begin with.
Here it matters that the theorem concerns cohomology with coefficients.
For a closed embedding of finite group schemes, coinduction is exact.
Given a \(G\)-module \(M\), the Eckmann--Shapiro lemma gives
\[
     H^\bullet(G,M)\cong H^\bullet(K,\operatorname{Coind}_G^K M).
\]
Thus a family of classes that works for all finite \(K\)-modules also
works, by restriction, for every \(G\)-module.

For ordinary infinitesimal group schemes, Friedlander and Suslin
embed \(G\) in a Frobenius kernel of a general linear group
\cite[\S1]{FS}. In centered matrix coordinates the equations of its
\(r\)-th Frobenius kernel are \(u_{ij}^{p^r}=0\). The useful feature
of these equations is their degree. If \(I\) is the augmentation
ideal of \(\mathcal O(G)\) and \(I^e=0\), then \emph{every} product
of \(e\) centered coordinates vanishes on \(G\). It therefore
suffices to find a finite linear subgroup whose defining ideal is
contained in the \(e\)-th power of the ideal of the identity.

Now include \(\C_n\) in \(\C_m\), with \(m\geq\max(n,2)\). The
inclusion \(i\) is a fully faithful exact tensor functor
\cite[\S4]{BEO}, so \((iI)^e=0\). At level \(m\) we can choose a new faithful
representation of \(iG\) on a projective object \(X\).
Section~\ref{sec:linear} constructs a finite subgroup \(K_X\) of
\(\GL(X)\) using the symmetric group norm on matrix coordinates.
Projectivity of \(X\) implies that this norm imposes no equations
of degree less than \(p^m\). Thus
\begin{equation}\label{eq:inequality}
   p^m\geq e \quad\Longrightarrow\quad iG\subseteq K_X.
\end{equation}
The exponent \(e\) belongs to \(G\) and stays fixed as \(m\) increases.
We can therefore choose \(m\) after fixing \(G\).

To obtain cohomology classes for \(K_X\), let \(B=\Dist K_X\) and
\(E=X\otimes X^*\). The primitives of \(B\) form a copy of \(E\)
and generate \(B\). We adjoin a copy of \(E\) in homological degree
one, with differential \(d(sx)=x\). This is the differential in
Etingof and Hu's quantized Koszul complex for an enveloping algebra
\cite[\S3.2]{EH}. For \(B=\Dist K_X\), the associated graded complex
has two factors, the Nichols algebras obtained from the symmetrizer
and the antisymmetrizer on tensor powers of \(E\). We compute its
homology using the tensor degree in these two factors.
For each simple of \(\Ver_p\), the starting calculation gives a single
positive homology line in weight \(p\). For the noninvertible simples
this is Etingof's calculation \cite[Proposition~5.1]{Etingof}. We treat
the two invertible simples in Lemma~\ref{lem:seed}.
Section~\ref{sec:calculation} follows this line up the tower. At each
step we include the object at the next level and tensor it with a
Steinberg module. Once we reach \(\C_m\), we tensor successively
with the natural \(\SL_2\)-module. Every indecomposable projective
occurs as a summand among the resulting objects.

To decide which classes survive, we use the coefficient of each
generator in Theorem~\ref{thm:calculation}. A generator in
homological degree \(j\) spans the
line \(\psi^{j+1}\), where \(\psi\) is the odd line in \(\Ver_p\)
and \(\psi^{\otimes2}\cong\one\).
Its dual gives a polynomial generator in the bar construction.
Placing it in a bar position adds one to the degree, so the coefficient
in degree \(d\) is \(\psi^d\). The same holds for products, since both
degrees and exponents add. Any differential from the \(E_1\)-page
onward in the spectral sequence of the filtered bar complex
would therefore give a map from \(\psi^d\) to \(\psi^{d+1}\).
There is no such map. Section~\ref{sec:classes} uses these permanent
classes for \(K_X\). For ordinary reductive groups, van der Kallen
related finite generation to universal classes for \(\GL_r\) and
constructed such classes for \(\GL_2\) \cite[Theorem~4.4]{vdK}.
Touz\'e constructed lifted universal classes for every \(r\geq2\) using
strict polynomial bifunctors \cite{T}. Touz\'e and van der Kallen
used these classes to prove cohomological finite generation for
reductive groups acting on finitely generated algebras \cite{TVK}.

To return to level \(n\), we use fullness of \(i\). It lets us bring
a morphism \(iY\to iZ\) back to a morphism \(Y\to Z\) in \(\C_n\).
An extension formed at level \(m\) may
have intermediate objects outside \(\C_n\). We therefore restrict
the classes for \(K_X\) to \emph{internal} cohomology, where they
are morphisms from \(\one\). The bar complex defining internal
cohomology commutes with \(i\). At level \(n\), a symmetric-power
splitting of Coulembier \cite[Corollary~3.2.3]{GR} lets us lift powers
of them to extensions there. This proves finite generation for the
connected group in Section~\ref{sec:scalar}. Section~\ref{sec:finish}
treats the component group and proves Corollary B.

\section{A finite subgroup of the general linear group}\label{sec:linear}

\subsection{Nichols algebras and the symmetric group norm}
Let \(V\in\C_m\). The symmetry of \(\C_m\) gives an action of \(S_a\)
on \(V^{\otimes a}\). Write
\[
 \N_+^a(V)=\im\Bigl(\sum_{\sigma\in S_a}\sigma\Bigr),\qquad
 \N_-^a(V)=\im\Bigl(\sum_{\sigma\in S_a}\sgn(\sigma)\sigma\Bigr),
 \qquad \N_\pm(V)=\bigoplus_{a\geq0}\N_\pm^a(V).
\]
The two operators are the symmetrizer and the antisymmetrizer,
without division by \(a!\). The first induces the norm map from
coinvariants to invariants. The second gives the same norm for the
action twisted by the sign character. We call the tensor degree \(a\)
the weight. Both algebras have the shuffle product and the
deconcatenation coproduct. For \(\N_-\) we place \(V\) in homological
degree one and use signed shuffles.

These are Nichols algebras \cite{Nichols} for the symmetry of \(V\)
and its negative. We use Rosso's quantum shuffle construction
\cite{Rosso}. Woronowicz used the braided antisymmetrizer to define
an exterior algebra \cite[\S3]{Woronowicz}. In the terminology of
Coulembier, Etingof and Ostrik, \(\N_-^a(V)\) is the alternating
power \(A^a(V)\), a quotient of \(\bigwedge^a V\)
\cite[\S2.3]{CEO}. Coulembier, Flake, Newton and Ostrik identify it
with the degree-\(a\) part of the signed Nichols algebra and discuss
the symmetrizer as well \cite[\S5]{CFNO}.

Multiplication of \(a\) letters in the shuffle algebra is the
corresponding norm on \(V^{\otimes a}\). Thus the norm images are
the homogeneous components of the subalgebra generated by \(V\). Cutting off
the first letter gives an inclusion
\(\N_\pm^a(V)\hookrightarrow V\otimes\N_\pm^{a-1}(V)\), since
composing all the cuts gives the inclusion into \(V^{\otimes a}\).

For \(V,W\in\C_m\) we have
\begin{equation}\label{eq:exponential}
 \N_\pm(V\oplus W)\cong\N_\pm(V)\otimes\N_\pm(W).
\end{equation}
For alternating powers this is \cite[(2.1)]{CEO}. In bidegree
\((a,b)\), first take the norms of an ordered tensor in
\(V^{\otimes a}\otimes W^{\otimes b}\), then sum over its shuffles.
Projection onto the summand in which all \(V\)-factors precede the
\(W\)-factors splits the shuffle map. All other orders are obtained
by permutations, giving the claimed isomorphism.

Finiteness of alternating powers follows from
\cite[Corollary~4.11]{CEO}. Applying this to \(\psi\otimes V\) also
gives finiteness for the symmetrizer, since permuting the odd lines
contributes the sign character. For degree bounds, write
\(\mathrm{St}_s\) for the Steinberg module of highest weight \(p^s-1\).
Newton's symmetric monoidal functor \(\overline F_m\) to \(\C_m\) is
defined on the ordinary \(\SL_2\)-modules \(\widetilde V\) for which
\(\mathrm{St}_{m-1}\otimes\widetilde V\) is tilting
\cite[\S3]{Newton}, \cite[Lemma~2.3]{CFNO}. By \cite[Theorem~5.8]{Newton}
we may choose such a \(\widetilde V\) with \(\overline F_m(\widetilde V)\cong V\).
Put \(t=\dim_k\widetilde V\). The functor carries each permutation of
\(\widetilde V^{\otimes a}\) to
the same permutation of \(V^{\otimes a}\). On an ordinary basis tensor
with \(r_i\) occurrences of the \(i\)-th letter, the unsigned norm is
\(\prod_i r_i!\) times the sum of its distinct rearrangements. Hence
it is zero for \(a>(p-1)t\). The signed norm is zero for \(a>t\),
since two letters then coincide. Both vanishing statements pass to \(V\).

\subsection{Projective objects and the action of \texorpdfstring{\(S_a\)}{the symmetric group}}
Fix \(m\geq2\) and put \(N=p^m\). For each simple \(L_i\in\C_m\),
choose a projective cover \(P_i\). If \(Z\in\C_m\), then
\(\dim\Hom(P_i,Z)=[Z:L_i]\). For \(X\in\C_m\), write
\[
                 M_i^a(X)=\Hom_{\C_m}(P_i,X^{\otimes a}).
\]
Permuting the factors of \(X^{\otimes a}\) makes this an ordinary
\(kS_a\)-module. We use the following decomposition, natural in \(Y,Z\),
\begin{equation}\label{eq:probe}
 \Hom(P_i,Y\otimes Z)\cong
 \bigoplus_{j,k}
 \bigl(\Hom(P_j,Y)\otimes\Hom(P_k,Z)\bigr)^{\oplus[L_j\otimes L_k:L_i]}.
\end{equation}
Indeed, the functor on \(\C_m\boxtimes\C_m\) obtained by composing
tensor product with \(\Hom(P_i,-)\) is exact. Its representing object
is projective. Decompose this object into summands
\(P_j\boxtimes P_k\) and evaluate on \(L_j\boxtimes L_k\) to obtain
the multiplicities. Fixing such a decomposition gives \eqref{eq:probe}.
In particular, the isomorphism commutes with group actions on \(Y\)
and \(Z\) \cite[Lemma~3.2.4]{Poly}, \cite[proof of Lemma~3.3(a)]{CFNO}.

The norm identifies coinvariants and invariants on a projective
\(kS_a\)-module. We use the next lemma for \(a<N\) to show that
the ideal of \(K_X\) has no equations in these degrees. We use its
assertion at \(a=N\) to compute the weight-\(N\) Koszul homology in
Section~\ref{sec:calculation}.

\begin{lemma}\label{lem:powers}
Let \(X\) be projective in \(\C_m\). For \(1\leq a<N\), all
\(M_i^a(X)\) are projective \(kS_a\)-modules. For \(a=N\), their
restrictions to the proper Young subgroups of \(S_N\) are projective.
If \(L_i\) is noninvertible, then \(M_i^N(X)\) itself is projective.
\end{lemma}

\begin{proof}
We adapt Coulembier and Flake's argument with the least tensor degree
in which projectivity fails \cite[proof of Lemma~4.8]{CF}.
Suppose that \(a<N\) is the least degree for which some \(M_i^a(X)\)
fails to be projective, and fix such an \(i\). A proper Young subgroup
preserves a partition of the letters into at least two nonempty sets.
By \eqref{eq:probe}, restriction to this subgroup is a direct sum of
external tensor products of modules in smaller degrees. Thus the
restriction is projective. Chouinard's theorem gives an elementary
abelian \(p\)-subgroup on which \(M_i^a(X)\) fails to be projective
\cite{Chouinard}. This subgroup acts transitively, since otherwise
it lies in the Young subgroup of its orbits. A faithful transitive
action of an abelian group is regular. Hence \(a=p^r\) and the
subgroup is \(E_r=(C_p)^r\).

The restriction to \(E_r\) has nonempty projective rank variety.
All its restrictions to proper subgroups are projective, so its
support avoids the hyperplanes defined over \(\mathbb F_p\)
\cite[Lemmas~1.9.5 and~1.9.8]{BensonRank}, \cite[Lemma~2.4]{CF}. The support criterion of
Coulembier and Flake gives a point \(\lambda\) and a symmetric monoidal
functor \(\Theta^\lambda:\Rep E_r\to\C_r\) such that
\(\Theta^\lambda(M_i^{p^r}(X)|_{E_r})\neq0\)
\cite[Lemmas~4.6, 4.8 and proof of Corollary~4.9]{CF}.
The corresponding higher Frobenius functor
\(\Phi:\C_m\to\C_m\boxtimes\C_r\) takes the \(p^r\)-th tensor power,
restricts its permutation action to \(E_r\), and applies
\(\Theta^\lambda\) in that factor. Since \(X\) and \(P_i\) are
projective, the nonvanishing just obtained implies that \(\Phi\) is
exact \cite[Proposition~5.2.4]{HF}. On morphisms \(\Phi\) sends
\(\lambda f\) to \(\lambda^{p^r}\Phi(f)\). Coulembier and Flake account
for this scalar twist in constructing their \(k\)-linear tensor functor
\(\C_m\to\C_1\boxtimes\C_r\) \cite[Remark~2.5 and Theorem~4.1]{CF}.
Including \(\C_1\) in \(\C_r\) and taking tensor product gives a
tensor functor \(\C_m\to\C_r\), which preserves Frobenius--Perron
dimensions. Put \(\delta_s=2\cos(\pi/p^s)\) and let \(V\) be the image
of the natural \(\SL_2\)-module in \(\C_m\). Then \(\FP(V)=\delta_m\),
whereas every object of \(\C_r\) has Frobenius--Perron dimension in
\(\mathbb Q(\delta_r)\) \cite[Corollary~4.44(ii)]{BEO}. Since
\(\mathbb Q(\delta_s)\) is the maximal real subfield of the \(2p^s\)-th
cyclotomic field, \([\mathbb Q(\delta_m):\mathbb Q(\delta_r)]=p^{m-r}\).
Thus \(\delta_m\notin\mathbb Q(\delta_r)\) for \(r<m\), a contradiction.
This proves the assertion for \(a<N\). Formula \eqref{eq:probe} now gives
projectivity on proper Young subgroups at \(a=N\).

It remains to treat a noninvertible \(L_i\) at \(a=N\). If \(M_i^N(X)\)
fails to be projective, the preceding argument gives an exact \(\Phi\)
with \(r=m\) whose value on \(X\) has nonzero evaluation at \(P_i\) in
the first factor. Since \(\FP(V)=\delta_m<2\), the object
\(\Phi(V)\) is simple, say
\(Y\boxtimes Z\). For any noninvertible simple \(L\), the evaluation
\(L\otimes L^*\twoheadrightarrow\one\) has nonzero kernel. Thus
\(L\otimes L^*\) has length at least two and \(\FP(L)^2\geq2\).
Since \(\FP(Y)\FP(Z)=\delta_m<2\), one of \(Y,Z\) is invertible.

If \(Z\) is invertible, then \(\FP(Y)=\FP(V)=\delta_m\).
Let \((\C_m)_{\rm ex}\) be the full subcategory of objects on which
the Frobenius functor preserves Frobenius--Perron dimension. Etingof and
Ostrik show that this subcategory admits a fibre functor to \(\C_1\)
\cite[Proposition~7.4 and Theorem~8.1]{EOFrob}. Its dimensions therefore
lie in \(\mathbb Q(\delta_1)\). Since \(m\geq2\), both \(V\) and \(Y\)
lie outside \((\C_m)_{\rm ex}\). On evaluating
\(\Phi(V)\) at \(P_Y\) in the first factor, we obtain
\(\Theta^\lambda(M_Y^N(V)|_{E_m})=Z\). A symmetric monoidal functor
preserves categorical dimension. Hence
\[
 [V^{\otimes N}:Y]=\dim M_Y^N(V)\equiv\dim Z=\pm1\pmod p .
\]
Lemma~4.2 of \cite{CF} now gives \(\FP(Y)<\FP(V)\), a contradiction.

Thus \(Y\) is one of \(\one,\psi\). Tensor powers of \(V\) generate
\(\C_m\) under sums and subquotients. By exactness, \(\Phi\) takes
values in \(\sVec\boxtimes\C_m\), since \(\C_1\) is semisimple and is
a Serre subcategory of \(\C_m\) \cite[Proposition~4.59(ii)]{BEO}.
Evaluation at \(P_i\) in the first factor is therefore zero. This
contradicts the choice of \(\Phi\).
\end{proof}

\subsection{The equations at the identity}
For \(V\in\C_m\) at any level \(m\geq1\), the quotient
\(\Sym(V^*)\twoheadrightarrow\N_+(V^*)\) defines a
finite additive subgroup \(U(V)\) of the affine space on \(V\).
In vector spaces, the basis calculation above identifies its ideal
with the ideal generated by the \(p\)-th powers of the coordinates.
For an ordinary matrix space these are the equations \(u_{ij}^p=0\).
Thus \(1+U(\End(X))\) is the first Frobenius kernel of \(\GL(X)\)
in ordinary matrix coordinates.

For an internal matrix algebra \(E\), we must still check that
translating the additive subgroup \(U(E)\) by the identity gives a
group under matrix multiplication. In \((1+u)(1+v)\) the only term
that additivity does not account for is \(uv\). With \(v\) fixed,
right multiplication by \(v\) is linear. This is why it is useful
to define \(U(E)\) by a norm that commutes with linear maps, including
linear maps over the test algebra.

\begin{proposition}\label{prop:linear}
Let \(m\geq1\), let \(X\in\C_m\), and let \(E=X\otimes X^*\) be its internal endomorphism
algebra. Put \(K_X=1+U(E)\). Then \(K_X\) is a finite closed subgroup
of \(\GL(X)\). Its distribution algebra \(B\) is generated by its
primitive object \(E\). Products of at most \(a\) primitives give
the distributions of order at most \(a\), and
\(\gr B\cong\N_+(E)\) as graded Hopf algebras.
If \(m\geq2\) and \(X\) is projective, the defining ideal of \(K_X\)
in centered matrix coordinates is contained in the \(p^m\)-th power
of the ideal of the identity.
\end{proposition}

\begin{proof}
Let \(R\) be a commutative algebra in \(\C_m\), allowing ind-objects.
An \(R\)-linear endomorphism of \(R\otimes E\) preserves \(U(E)(R)\).
Indeed, its transpose commutes with the norm on tensor powers over
\(R\), and extension of scalars from \(\one\) to \(R\) preserves
the norm images by exactness. Apply this to right multiplication by
\(v\in U(E)(R)\). For \(u\in U(E)(R)\), we obtain \(uv\in U(E)(R)\).
Since \(U(E)\) is additive, the product
\((1+u)(1+v)=1+(u+v+uv)\) belongs to \(K_X(R)\).
The universal matrix \(u\) has coefficients in the augmentation ideal
of the finite graded algebra \(\N_+(E^*)\). This ideal is nilpotent.
Thus \((1+u)^{-1}\) is a finite sum of powers of \(u\), with constant
term \(1\), and belongs to \(K_X\) by the same argument. Translation
defines a closed immersion into the endomorphism scheme. It factors
through \(\GL(X)\), giving the required closed subgroup.

Write \(J\) for the augmentation ideal of \(\mathcal O(K_X)\).
Since \(\N_+(E^*)\) is generated in weight one,
\(J^a=\bigoplus_{b\geq a}\N_+^b(E^*)\). In the associated graded
algebra the term \(uv\) in the group law disappears, so the coproduct
is the additive one. Dualizing the filtration by powers of \(J\)
gives the order filtration of \(B\) and \(\gr B=\N_+(E)\). Here the
two dual norm images agree because the norm is its own transpose
under tensor duality. The primitive object of \(B\) is
\((J/J^2)^*=E\). Since the associated graded algebra is generated in
weight one, induction on the order proves the assertion about products.

Now assume \(X\) is projective and \(m\geq2\). Then \(E^*\) is
projective. For a projective generator \(D\) of \(\C_m\), the functor
\(\Hom(D,-)\) commutes with coinvariants, invariants and images.
Under this functor the quotient
\(\Sym^a(E^*)\twoheadrightarrow\N_+^a(E^*)\) is the map from
coinvariants onto the image of the norm on \(\Hom(D,(E^*)^{\otimes a})\).
This \(kS_a\)-module is projective for \(a<p^m\) by
Lemma~\ref{lem:powers}. For a free group module the norm identifies
coinvariants with invariants. It does the same for a projective
summand. The quotient is therefore an isomorphism for \(a<p^m\),
which proves the assertion about the defining ideal.
\end{proof}

At level one, for \(p>3\), Venkatesh describes affine group schemes in \(\Ver_p\)
by Harish--Chandra pairs \cite{Venkatesh}. Kannan identifies the
distributions of the first Frobenius kernel of \(\GL(X)\) with the
restricted enveloping algebra of its Lie
algebra \cite[Proposition~3.10]{Kannan}. In the distributions at the
identity this is the subalgebra generated by \(E\). By
Proposition~\ref{prop:linear} the same holds for \(\Dist K_X\), so
duality identifies \(K_X\) with the first Frobenius kernel in \(\C_1\).
For \(p=3\) we have \(\C_1=\sVec\). In centered matrix coordinates
the norm gives the truncated polynomial algebra on the even entries,
with each cube zero, tensored with the exterior algebra on the odd
entries. These are the coordinates of the first Frobenius kernel
of the general linear supergroup.

\begin{corollary}\label{cor:embed}
Let \(G\) be a finite group scheme in \(\C_n\) with coordinate
augmentation ideal \(I\), and suppose \(I^e=0\).
For every \(m\geq\max(n,2)\) with \(p^m\geq e\), there is a projective
\(X\in\C_m\) and a closed immersion \(iG\hookrightarrow K_X\).
\end{corollary}
\begin{proof}
Put \(A=\Dist(iG)\). Choose a nonzero projective \(T\in\C_m\) and let
\(X=A\otimes T\), with the regular action on \(A\) and the trivial
action on \(T\). The object \(X\) is projective by rigidity. Evaluation
at \(1\) is a left inverse to the action map
\(A\to\underline{\End}(A)\). The map
\(\underline{\End}(A)\to\underline{\End}(X)\) is also injective,
since the coevaluation \(\one\to T\otimes T^*\) is a nonzero map from
a simple object. Dually the matrix coefficients of \(X\) surject onto
\(\mathcal O(iG)\), giving a closed immersion \(iG\to\GL(X)\).
Its centered coordinates lie in \(iI\). The equations of \(K_X\)
therefore vanish on \(iG\) by Proposition~\ref{prop:linear} and
\((iI)^{p^m}=0\).
\end{proof}

If \(n\geq2\) and \(\Dist G\) is generated by primitives, one can take
\(m=n\) without the bound on \(e\). Indeed the tangent map of the same
faithful representation takes its values in \(E\). Inside distributions
on the formal linear group, \(\Dist K_X\) contains the algebra generated
by this image, hence contains \(\Dist G\).

\section{A filtered differential graded Hopf algebra}\label{sec:operators}

Consider first the one-variable algebra \(k[x]/(x^p)\). Its relation
suggests how to look for a class. Adjoin a letter \(sx\) with \(d(sx)=x\).
Then \(d(x^{p-1}sx)=x^p=0\). In the two-term complex for
\(k[x]/(x^p)\), the original generator has become a boundary and
its relation has given a nonzero homology class. This algebra is the
restricted enveloping algebra of a line with zero \(p\)-operation.
In Friedlander and Parshall's spectral sequence for restricted Lie
algebra cohomology, the corresponding \(p\)-power relation contributes
a polynomial generator in cohomological degree two \cite{FP}. For \(\Dist K_X\)
there is a whole object of primitive generators, and their products
need not commute. We filter by the number of letters so that we can
first carry out the homology calculation with commuting primitives.

Let \(B\) be a finite cocommutative Hopf algebra in \(\C_m\), and let
\(P=\operatorname{Prim}B\) be the kernel of the reduced coproduct on
\(\ker(B\to\one)\). Write \(sP\) for a copy of \(P\) in homological
degree one. We construct a differential graded Hopf algebra containing
\(B\) in degree zero. Its differential takes \(sx\) to \(x\) for
\(x\in P\). We use element notation for identities of morphisms on \(P\).

The comparison with the quantized Koszul complex of Etingof and Hu
\cite[\S3.2]{EH} is given in homological degree \(j\) by
\[
 U(P)\otimes\bigwedge^j P\ \longrightarrow\
 B\otimes\N_-^j(P).
\]
The first factor map extends the inclusion of the primitives in \(B\).
The second is the quotient from the exterior power onto the image of
the antisymmetrizer. The rule \(d(sx)=x\) is the same on both sides.
To obtain a complex on the right we must show that \(d\) respects
the extra relations in the signed Nichols algebra.

\begin{lemma}\label{lem:envelope}
The adjoint action of \(B\) on \(P\) defines a functorial augmented
cocommutative differential graded Hopf algebra
\[
 Q_B=\N_-(P)\rtimes B,\qquad d(sx)=x,\quad d(b)=0\quad(b\in B).
\]
Its terms are internally free left \(B\)-modules
\(B\otimes\N_-^j(P)\). The complex is bounded and \(H_0(Q_B)=B/BP\).
For \(B=\Dist K_X\), filter \(Q_B\) by total tensor degree, giving
both \(E=\underline{\End}(X)\) and \(sE\) filtration degree one. Then
\begin{equation}\label{eq:symbol}
  \gr Q_B=Q(E),\qquad Q(E)=\N_+(E)\otimes\N_-(E),\qquad d(sx)=x .
\end{equation}
\end{lemma}

\begin{proof}
First use the exterior algebra on \(sP\) in the smash product. The
cross relation between \(b\) and \(sx\) is compatible with the
differential, since its differential is the identity
\[
              bx=\sum(\operatorname{ad}_{b_{(1)}}x)b_{(2)}.
\]
The differential of an exterior relation on two generators vanishes
by antisymmetry of the bracket on \(P\). Thus \(d\) is a derivation.
It is also a coderivation since both \(sx\) and \(x\) are primitive,
and \(d^2=0\) on the generators. For an ordinary Lie algebra
\(\mathfrak g\) and \(B=U(\mathfrak g)\), the same formulas on
\(U(\mathfrak g)\otimes\bigwedge^\bullet\mathfrak g\) give the
Chevalley--Eilenberg differential \cite{ChevEil,Koszul}.
Etingof and Hu construct this differential in the Verlinde category
and compute the homology for linearly reductive Lie algebras in
\(\Ver_p^+\) \cite[Lemma~3.2 and Proposition~3.3]{EH}.

We show that \(d\) descends to the signed Nichols algebra \(\N_-(P)\). Consider any
graded commutative Hopf quotient of the exterior algebra generated by
\(sP\). In degree \(a\), take the component of the coproduct in
bidegree \((i,a-i)\) and compose with multiplication. The composite
is \(\binom ai\) times the identity. Indeed, each choice of \(i\)
letters gives the original word after multiplication, since the two
permutations contribute the same sign. If a primitive occurs in
degree \(a>0\), all the interior binomial coefficients vanish in \(k\).
Hence \(a\) is a power of \(p\).

In the first degree \(a\) where the map to \(\N_-(P)\) has a kernel,
the kernel consists of primitives. Its reduced coproduct is zero
because the map is injective in lower degrees. This kernel is stable
under the adjoint action of \(B\). We claim that its differential
vanishes. Here \(a=p^r>1\), since the map is an isomorphism in
degree one. The differential of a primitive would be primitive of
degree \(p^r-1\). The coalgebra of the smash product is a tensor
product. Its primitives are precisely the direct sum of the primitive
objects of the factors, as one sees by applying the counits to the
mixed terms of the coproduct. Since \(B\) is in degree zero, a
positive-degree primitive must lie in the exterior quotient. For odd
\(p\), \(p^r-1\) is not a power of \(p\). This proves the claim.
Quotient by the ideal of this kernel and repeat in increasing degree.
The differential therefore descends to \(Q_B\).

The antipode identifies the terms of the smash product with
\(B\otimes\N_-^j(P)\) as left \(B\)-modules. Finiteness of
\(\N_-(P)\) gives boundedness, and the image of \(d\) in \(B\) is
\(BP\). For \(B=\Dist K_X\), Proposition~\ref{prop:linear} gives
\(P=E\) and \(\gr B=\N_+(E)\). On moving a primitive \(x\) past \(sy\),
the correction \(s[x,y]\) has filtration degree one. The two generators thus
commute in the associated graded, with the signs of their degrees.
The decomposition into left \(B\)-modules now gives \eqref{eq:symbol}.
\end{proof}

\subsection{Internal cohomology}
For an augmented algebra \(A\) and an \(A\)-module \(M\), let
\(\HH^d(A,M)\) denote internal cohomology at the augmentation. This is
an object of \(\C_m\). For an algebra in degree zero, put
\(\bar A=\ker(A\to\one)\). The normalized bar resolution has terms
\(A\otimes\bar A^{\otimes a}\), so the cochains for internal cohomology
have terms \((\bar A^{\otimes a})^*\otimes M\). Their differential
uses multiplication in \(A\) and its action on \(M\). For a connective
differential graded algebra we include its internal differential and
take the total complex. Each bar letter adds one to cohomological
degree in addition to its homological degree. In particular only
finitely many lengths occur in each total degree in the complexes below.

\begin{example}
For a one-dimensional vector space, the complex \(Q(E)\) in
\eqref{eq:symbol} is \(D\otimes\bigwedge(sx)\), where \(D=k[x]/(x^p)\).
It has two terms \(D\,sx\xrightarrow{x}D\). Thus \(H_0=k\) and
\(H_1=k\,x^{p-1}sx\), with both \(x\) and \(sx\) of weight one.
The positive generator has weight \(p\) and square zero. In the
reduced bar construction of this homology algebra, all multiplication
faces vanish. A bar word of length \(a\) gives the \(a\)-th power of
one dual class of cohomological degree two. At weight \(ap\) these
classes have only the one bar length \(a\), so there are no further
differentials or multiplicative extensions. Thus the relation
\(x^p=0\) gives a polynomial generator of \(\HH^\bullet(Q(E),k)\).
\end{example}

\section{Koszul homology on projective objects}\label{sec:calculation}

Fix \(m\geq2\), and put \(N=p^m\) and \(h=p^{m-1}\). For \(X\in\C_m\)
the component of \(Q(X)\) in tensor degree \(a\) and homological degree
\(j\) is \(\N_+^{a-j}(X)\otimes\N_-^j(X)\). We keep both gradings.
We write \(\psi^j\) for the \(j\)-th tensor power of the odd line of
\(\Ver_p\), viewed in \(\C_m\). Powers of \(\psi\) only depend on the
parity of \(j\). Benson and Etingof computed the homology of the
Koszul complex formed from the usual symmetric and exterior powers
of the natural \(\SL_2\)-module in \(\C_m\) \cite[Corollary~6.6]{BE}.
Here \(X\) is any projective object, and the powers in \(Q(X)\) are
the images of the two norms.

\begin{theorem}\label{thm:calculation}
Let \(X\in\C_m\) be projective. Then \(H_*(Q(X))\) is an exterior
algebra on finitely many lines of weight \(N\). Each generator
of homological degree \(j\) spans a copy of \(\psi^{j+1}\).
The internal cohomology \(\HH^\bullet(Q(X),\one)\) is a polynomial
algebra on lines of weight \(N\), with coefficient line \(\psi^d\)
for each generator of cohomological degree \(d\).
\end{theorem}

Lemma~\ref{lem:powers} explains why we first look in weight \(N\).
In positive weights below \(N\)
the modules \(M_i^a(X)\) are projective, so taking coinvariants
preserves exactness in each weight. At \(N\) projectivity is
still available on every proper Young subgroup. The interior terms of
the simplex complex are induced from two-block Young subgroups.
The two end terms involve the norm from coinvariants to invariants.
Its kernel accounts for degree one. In higher homological degrees the
same complex computes group homology. Tate cohomology puts these
groups in a single sequence \cite[Chapter~XII]{CartanEil}.

\subsection{Tate cohomology of the symmetric group}
Let \(P_i\) and \(M_i^a(X)\) be as in \eqref{eq:probe}. For \(0<a<N\),
Lemma~\ref{lem:powers} identifies the quotient symmetric and exterior
powers with the corresponding norm images. Apply \(\Hom(P_i,-)\)
to the subcomplex of weight \(a\). In degree \(j\) we obtain the
coinvariants of \(M_i^a(X)\otimes\bigwedge^j k^a\) under \(S_a\).
Indeed, the exterior basis indexed by \(j\)-element subsets records
which positions were suspended. The Koszul differential removes one
such position with its sign. On \(\bigwedge^\bullet k^a\) it is
contraction with the sum of the coordinates. This complex is exact,
and so is its tensor product over \(kS_a\) with the projective
module \(M_i^a(X)\), using the inverse action to pass to a right
module. Thus \(H_*(Q(X))\) vanishes in weights \(0<a<N\).

Put \(S=S_N\) and \(M=M_i^N(X)\). Tensoring the same exact complex
with \(M\) over \(k\) gives an exact sequence of \(S\)-modules
\[
 0\longrightarrow M\otimes\sgn\longrightarrow
 M\otimes\bigwedge^{N-1}k^N\longrightarrow\cdots\longrightarrow
 M\otimes k^N\longrightarrow M\longrightarrow0 .
\]
For \(0<j<N\) the term in degree \(j\) is induced from
\(S_{N-j}\times S_j\). On this subgroup it uses the restriction of
\(M\) twisted by the sign on the second factor. Lemma~\ref{lem:powers}
therefore makes each interior term projective. In the stable category
of \(kS\)-modules we obtain \(\Omega^{N-1}M\cong M\otimes\sgn\),
where \(\Omega\) denotes the syzygy. Twisting again by the sign gives
a period \(2(N-1)\) for the Tate cohomology \(\Tate^\bullet(S,M)\).

In degrees \(2\leq j<N\) the homology of the sequence of coinvariants
is \(\operatorname{Tor}^{kS}_{j-1}(k,M)=\Tate^{-j}(S,M)\).
In degrees zero and one it vanishes by right exactness. To pass from
these coinvariants to \(Q(X)\) in weight \(N\), we replace the two end
terms by their norm images. At the bottom this replaces \(M_S\) by the
image of \(M_S\to M^S\). Its kernel, which is \(\Tate^{-1}(S,M)\),
becomes the homology in degree one. The quotient at the top leaves
the image of the boundary in degree \(N-1\) unchanged. In \(Q(X)\)
the bottom multiplication is surjective, and the differential out of
the top is the injective component of the deconcatenation coproduct
\(\N_-^N(X)\hookrightarrow X\otimes\N_-^{N-1}(X)\) after applying
\(\Hom(P_i,-)\). Hence the two
end terms have zero homology and
\begin{equation}\label{eq:tate}
 \Hom(P_i,H_j(Q(X))_N)=\Tate^{-j}(S,M_i^N(X)),
 \qquad 1\leq j<N .
\end{equation}

The action of \(-1\in\SL_2\) gives the parity grading on \(\C_m\).
Suppose \(X\) is homogeneous of parity \(e\in\{0,1\}\). Since \(N\)
is odd, \(X^{\otimes N}\) has the same parity. Of the two invertible
simples, only \(\psi^e\) can occur in it. For a noninvertible \(L_i\),
the right side of \eqref{eq:tate} vanishes by Lemma~\ref{lem:powers}.
Thus the only composition factor of \(H_j(Q(X))_N\) that can occur
is \(\psi^e\). Since \(\C_1\) is semisimple and closed under extensions
in \(\C_m\), the homology is a direct sum of copies of that line.
It remains to compute the Tate groups of the single module
\[
                  U(X)=\Hom(P_{\psi^e},X^{\otimes N}).
\]

\subsection{The Steinberg modules}
Write \(T(a)\) for the indecomposable \(\SL_2\)-tilting module of
highest weight \(a\), or for its image in \(\C_m\).
Let \(Y_b\) be the simple of highest weight \(b\) in \(\C_1\), for
\(0\leq b\leq p-2\), and let \(\iota\) denote inclusion from one level
to the next. At level \(m\) put
\[
           W_b=T(h-1)\otimes\iota^{m-1}Y_b.
\]
Here \(T(h-1)\) is the \((m-1)\)-st Steinberg module. Steinberg's
tensor product theorem \cite{Steinberg} gives an ordinary tilting lift of \(W_b\)
of highest weight \(h(b+1)-1\) and dimension \(h(b+1)\). The
corresponding object at level one is \(Y_b\).

\begin{lemma}\label{lem:seed}
The only positive homology of \(Q(W_b)\) is a copy of \(\psi^b\) in
homological degree \(h(b+1)\) and weight \(N\).
\end{lemma}
\begin{proof}
Consider first \(Y_b\) at level one. For \(0<b<p-2\) its last nonzero
symmetric and exterior powers have exponents \(p-b-1\) and \(b+1\),
respectively \cite[Proposition~2.4 and \S6]{EOV}. Both are less than \(p\), so the norms agree with the
usual powers in this range. Etingof's Koszul calculation gives the
stated line in bidegree \((b+1,p)\) \cite[Proposition~5.1]{Etingof}.
For \(b=0\) the cycle is \(x^{p-1}sx\) from Section~\ref{sec:operators}.
For \(b=p-2\) we have \(Y_b=\psi\). The unsuspended factor is exterior
and the suspended factor is truncated polynomial. The differential
on \((sx)^i\) has coefficient \(i\) for \(1\leq i<p\). Thus the
positive cycle is \(x(sx)^{p-1}\) in degree \(p-1\). In all cases
the last nonzero norm exponents add up to \(p\).

For the induction from level \(r\) to level \(r+1\), denote the object
at level \(r\) by \(Y\). Write \(w=p^r\), \(u=p^{r-1}(b+1)\), and let
\(a_+,a_-\) be the last nonzero exponents of \(\N_+(Y),\N_-(Y)\).
We prove at the same time that \(a_++a_-\leq w\). Let \(D=k^p\)
be the natural \(\GL_p\)-module. We use the transfer functor of
Coulembier, Flake, Newton and Ostrik
\cite[Definition~3.2 and Lemma~3.3]{CFNO} for the homomorphism
\(\SL_2\to\GL_p\) defined by \(T(p-1)\). On \(D\boxtimes Y\) this
functor gives \(T(p-1)\otimes\iota Y\), which is \(W_b\) at level
\(r+1\) by Frobenius compatibility \cite[\S5]{Newton}.

After forgetting the \(\GL_p\)-action, \(D\boxtimes Y\) is a direct
sum of \(p\) copies of \(Y\). Thus before transfer we have \(p\)
copies of the old homology generator. Their exterior product is a
candidate for the new generator. Its degree and weight are both
multiplied by \(p\), and its multiplicity space is a determinant,
which restricts trivially to \(\SL_2\). To use this product we must
know that transfer commutes with the homology of this complex.

The transfer functor is symmetric monoidal on its domain. It is exact
on the Serre subcategory in which every diagonal torus weight
\((\mu_1,\ldots,\mu_p)\) satisfies \(0\leq\mu_i\leq w\).
For quotient symmetric and exterior powers the corresponding transfer
argument is \cite[Proposition~3.4]{CFNO}, following
\cite[Proposition~4.9]{Newton}. For a norm image we must preserve
both the epimorphism onto the image and its inclusion in the tensor power.
To apply this exactness, restrict \(D\boxtimes Y\) to the diagonal
torus. It is the sum of \(p\) copies of \(Y\), one for each coordinate.
By \eqref{eq:exponential} the coordinates in either norm are at most
\(a_\pm\). In multiplication by one letter and in the first coproduct
cut they are at most \(a_\pm+1\leq w\), since both \(a_+,a_-\) are
positive. Thus transfer preserves the surjections given by these
multiplications and the injections given by the cuts. Iterating both
maps factors the norm on the full tensor power as the same surjection
followed by the same injection after transfer. The intermediate object
is therefore the norm image. Monoidality also identifies its product
and coproduct. Its top exponent is at most \(pa_\pm\).
In the whole Koszul complex each coordinate is at most \(a_++a_-\leq w\).
The functor is consequently exact on its cycles and boundaries, so we
can apply it to the homology. The two new bounds add up to at most \(pw\),
as needed for the induction.

Before transfer, \eqref{eq:exponential} and the K\"unneth formula
identify the homology with an exterior algebra on \(p\) copies of the
line in bidegree \((u,w)\). We determine the \(\GL_p\)-action on
these generators. Include the \(j\)-th coordinate copy of \(Y\),
apply \(g\in\GL_p(k)\), and project onto the \(i\)-th copy. The
composite is \(g_{ij}\operatorname{id}_Y\), which acts in weight \(w\)
by \(g_{ij}^w\). Hence the multiplicity space is the Frobenius twist
\(D^{(r)}\). Its exterior powers are the ordinary ones, tensored in
exterior degree \(l\) with \((\psi^b)^{\otimes l}\). Indeed the
combined homological and internal parity of the positive line is odd.

On restriction to \(\SL_2\), \(D^{(r)}\) becomes \(\mathrm{St}_1^{(r)}\).
Steinberg's tensor product theorem gives
\(\mathrm{St}_r\otimes\mathrm{St}_1^{(r)}\cong\mathrm{St}_{r+1}\)
\cite{Steinberg}. The functor \(\overline F_{r+1}\) kills
\(\mathrm{St}_{r+1}\) and sends \(\mathrm{St}_r\) to a nonzero projective
\cite[Theorem~4.5(ii)]{BEO}. By monoidality, the image of
\(\mathrm{St}_1^{(r)}\) tensored with this projective is zero.
Tensoring by a nonzero object in a tensor category is faithful, so
\(D^{(r)}\) has zero image under transfer.
For \(1\leq l<p\), \(\bigwedge^l D^{(r)}\) is a direct summand of
its \(l\)-th tensor power by the alternating idempotent. These
summands also have zero image. For \(l=p\), the exterior power is
the determinant. It restricts to the trivial \(\SL_2\)-module, and
its torus weight \((w,\ldots,w)\) is in the range of exactness.
Although the \(p\)-fold tensor power has weights outside that range,
we only need to transfer the determinant itself. Its image has
coefficient \(\psi^{bp}=\psi^b\), degree \(pu\) and weight \(pw\).
This proves the induction.
\end{proof}

\subsection{Tensoring with the natural module}
Let \(V=T(1)\). We will use the projectives
\(X_{b,t}=W_b\otimes V^{\otimes t}\), where \(0\leq t\leq h-1\).
The reason to tensor with \(V\) is that it raises the highest weight
of an ordinary tilting lift by one. Starting at \(h(b+1)-1\), these
successive highest weights run through those of all indecomposable projectives.
We thus need a rule that computes the change in \(U(X)\) when we
pass from \(X\) to \(X\otimes V\).

The parity changes at every step, since \(V\) is odd for the central
element \(-1\in\SL_2\). In \eqref{eq:probe}, tensoring the surviving
line for \(X\) with \(\psi\) gives the line of the new parity. This
suggests looking for \(\psi\) in \(V^{\otimes N}\). Its ordinary
highest weight is \(\mu=(p-2)h\) \cite[\S4]{BEO}. A basis
tensor of \((k^2)^{\otimes N}\) with \(j\) minus signs has weight
\(N-2j\). Solving \(N-2j=\mu\) gives \(j=h\). Thus the weight we
want has a basis indexed by \(h\)-element subsets. The top tilting
summand \(T(N)\) contributes to this ordinary weight space and has
zero image in \(\C_m\). We use the following two subset maps to remove
its contribution equivariantly.

Let \(A_h\) be the permutation module of \(S=S_N\) on these subsets.
Let \(\eta:k\to A_h\) send \(1\) to the sum of these subsets, and let
\(\epsilon:A_h\to k\) send each subset to \(1\). Since
\(p\mid\binom Nh\), we have \(\epsilon\eta=0\). Set
\[
                         K=\ker\epsilon/\im\eta.
\]
We take stable isomorphisms in the category of finite \(kS\)-modules,
so that projective summands may be omitted.

\begin{lemma}\label{lem:subset}
For any homogeneous projective \(X\in\C_m\), there is a stable
isomorphism \(U(X\otimes V)\cong U(X)\otimes K\).
\end{lemma}

\begin{proof}
\textbf{Step 1.} We realize \(K\) as a weight space in the quotient
defining \(\C_m\). Put \(Z=(k^2)^{\otimes N}\). Identify \(Z_\mu\)
with \(A_h\) by the positions of the minus signs, and consider
the divided powers of the raising operator on the three weight spaces
\[
        Z_{-N}\xrightarrow{\,E^{(N-h)}\,}Z_\mu
                      \xrightarrow{\,E^{(h)}\,} Z_N .
\]
On these bases the maps are \(\eta\) and \(\epsilon\), respectively.
Their middle homology is \(K\), with its permutation action.

Decompose \(Z=T(N)\oplus Z'\). There is only one summand of highest
weight \(N\), and \(Z'\) has weights of absolute value at most \(N-2\).
With \(\chi_j\) denoting the Weyl character, the character of \(T(N)\)
is \(\chi_N+\chi_{N-2}\). Donkin's tensor product formula for tilting
modules gives \(T(N)=T(p)\otimes T(h-1)^{(1)}\)
\cite[\S2]{Donkin}. The character of \(T(p)\) is
\(\chi_p+\chi_{p-2}\), and \(T(h-1)\) is Steinberg
\cite[Lemmas~1.1 and~1.4]{DH}. Thus the three indicated weight spaces of \(T(N)\)
have dimensions \(1,2,1\). The two outer spaces of \(Z\) already
belong to \(T(N)\). Since \(\eta\) is injective and \(\epsilon\)
is surjective, their complex is exact on \(T(N)\). On \(Z'\) the
middle homology is just \(Z'_\mu\).

Newton realizes \(\C_m\) as the Serre quotient of the subcategory
of \(\Rep\SL_2\) with highest weights at most \(N-2\), killing
the simples with highest weights \((p-1)h,\ldots,N-2\)
\cite[Theorem~2]{Newton}. On this subcategory the functor of taking
the \(\mu\)-weight space is exact. It vanishes on each killed simple.
Indeed, such a simple is \(L(a)\otimes L(p-1)^{(m-1)}\) with
\(0\leq a\leq h-2\), where \(L(j)\) is the ordinary simple of
highest weight \(j\). The second factor has weights in \(2h\mathbb Z\),
whereas \(\mu=(p-2)h\) is an odd multiple of \(h\). Adding a weight
of absolute value at most \(h-2\) cannot give \(\mu\).
The weight functor therefore descends to \(\C_m\), where it is
represented by a projective \(R\). The projective cover \(P_\psi\)
occurs in \(R\) once, since \(\psi\) is represented by \(L(\mu)\)
and \(L(\mu)_\mu\) has dimension one.

We obtain \(K\cong\Hom(R,V^{\otimes N})\) as \(kS\)-modules. To see
the equivariance, write an endomorphism of \(Z=T(N)\oplus Z'\) in
blocks. Taking the middle homology above kills \(T(N)\), and passage
to \(\C_m\) kills \(T(N)\) because it belongs to the tensor ideal
generated by \(T(N-1)\) \cite[\S4]{BEO}. On both sides
only the block \(Z'\to Z'\) contributes. The identification with the
\(\mu\)-weight space is natural for this block. Applying this to each
permutation of tensor positions proves equivariance.

\smallskip
\noindent\textbf{Step 2.} Let \(\ell=\psi^e\) be the parity line of
\(X\). Apply \eqref{eq:probe} to \(X^{\otimes N}\otimes V^{\otimes N}\)
and \(P_{\ell\psi}\), using the diagonal \(S\)-action. For a
noninvertible simple \(L_j\) in the first factor, \(M_j^N(X)\) is
projective by Lemma~\ref{lem:powers}. Its tensor product with any
\(kS\)-module remains projective. The line of parity opposite to \(X\)
has zero multiplicity. For \(L_j=\ell\), the
multiplicity attached to \(L_k\) is
\([\ell\otimes L_k:\ell\psi]\), which is \(1\) for \(L_k=\psi\)
and zero otherwise. Hence stably
\[
             U(X\otimes V)\cong U(X)\otimes M_\psi^N(V).
\]

It remains to replace \(P_\psi\) in the last expression by \(R\).
The tensor unit has zero multiplicity in \(V^{\otimes N}\) by parity.
For a noninvertible \(L_k\), \eqref{eq:probe} shows that
\(U(X)\otimes M_k^N(V)\) is a direct summand of
\(M_{\ell\otimes L_k}^N(X\otimes V)\). This module is projective by
Lemma~\ref{lem:powers}, since \(X\otimes V\) is projective and
\(\ell\otimes L_k\) is noninvertible. Thus every such summand from
\(R\) may be omitted. Its one copy of \(P_\psi\) gives the asserted
stable isomorphism.
\end{proof}

\subsection{The degrees and multiplicities in weight \texorpdfstring{\(N\)}{N}}
Set \(s_b=h(b+1)\). By Lemma~\ref{lem:seed} and \eqref{eq:tate},
in the interval \([-(N-1),-1]\) the only nonzero Tate group of
\(U(W_b)\) has dimension one in degree \(-s_b\).
To determine the other half of the period, let \(I_\ell\) be the
injective hull of the parity line \(\ell\) of \(W_b\). We have
\[
 \Hom(P_\ell,Z)^*\cong\Hom(Z,I_\ell)
       \cong\Hom(I_\ell^*,Z^*),\qquad I_\ell^*\cong P_\ell.
\]
The module \(W_b\) is self-dual. On its \(N\)-th tensor power
the resulting duality commutes with the permutation action, with
the contragredient action on the dual. Thus \(U(W_b)\) is self-dual
as a \(kS\)-module. Splicing a projective resolution of \(k\) to its
\(k\)-dual pairs degree \(i\) of the complete resolution with degree
\(-i-1\). Tate duality thus identifies
\(\Tate^i(S,U(W_b))^*\) with \(\Tate^{-i-1}(S,U(W_b)^*)\)
\cite[Chapter~XII, Theorem~6.4]{CartanEil}.
The other nonzero group in a period occurs in degree \(s_b-1\).

Put \(U=U(X_{b,t})\). The module \(U\otimes A_h\) is induced from
the restriction of \(U\) to \(S_h\times S_{N-h}\), which is projective
by Lemma~\ref{lem:powers}. Hence \(L=\ker(U\otimes A_h\to U)\)
is stably \(\Omega U\). Tensoring the definition of \(K\) with \(U\)
gives an exact sequence \(0\to U\to L\to U\otimes K\to0\).
Its Tate sequence contains the terms
\[
\begin{aligned}
 \Tate^i(S,U)&\longrightarrow\Tate^{i-1}(S,U)
 \longrightarrow\Tate^i(S,U\otimes K)\\
 &\longrightarrow\Tate^{i+1}(S,U)\longrightarrow\Tate^i(S,U).
\end{aligned}
\]
If no consecutive degrees of \(U\) have nonzero Tate groups, the first
and last maps vanish. By Lemma~\ref{lem:subset}, the dimension in
degree \(i\) for \(X_{b,t+1}\) is then the sum of the dimensions in
degrees \(i-1\) and \(i+1\) for \(X_{b,t}\).

We verify this condition throughout the required range. Modulo
\(2(N-1)\), the two initial degrees \(-s_b,s_b-1\) have distances
\(2s_b-1\) and \(2(N-1)-(2s_b-1)\) around the period. Both are at
least \(2h-1\). After \(t\) steps, degrees coming from the same
initial degree have the same parity. Degrees coming from different
initial degrees are at least \(2h-1-2t\) apart. For \(t\leq h-2\)
this is at least three. Induction therefore gives the addition rule up
to and including \(t=h-1\). In this range all shifts of \(-s_b\) stay
in the negative half of the period and all shifts of \(s_b-1\) stay in
the other half. We obtain
\begin{equation}\label{eq:count}
 \sum_{j=1}^{N-1}\dim\Tate^{-j}(S,U(X_{b,t}))\,z^j
                      =z^{s_b}(z+z^{-1})^t .
\end{equation}
For instance, at level two the Steinberg module \(W_0=T(p-1)\) has
one positive line, in degree \(p\). For \(W_0\otimes V\) the formula
gives two lines of weight \(p^2\), one in degree \(p-1\)
and one in degree \(p+1\). Both now have coefficient \(\psi\).
At every step the two possible shifts change the parity of the
degree, just as tensoring with \(V\) changes the coefficient line.

\subsection{Products in higher weights}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:calculation}]
Let \(X=X_{b,t}\), write \(H=H_*(Q(X))\), and put \(c=2^t\).
By \eqref{eq:tate} and \eqref{eq:count}, \(H\) contains \(c\) lines
in weight \(N\). They are all isomorphic to \(\psi^{b+t}\), since
\(X\) has parity \(b+t\). Their homological degrees have parity
\(s_b+t\equiv b+t+1\pmod2\). Hence each line has odd combined parity
and its square vanishes. Each is primitive, since \(H\) vanishes in
weights strictly between \(0\) and \(N\).

These lines generate an exterior subalgebra of \(H\). Indeed, the
graded commutation relations give a Hopf algebra map from the exterior
algebra to \(H\), injective on generators. A kernel of least positive
weight would consist of primitives of exterior length at least two.
There are no such primitives. In the coproduct, project the first
factor to a specified generator and the second to a monomial on
distinct remaining generators. This reads off, up to sign, the
coefficient of their product. In particular the product \(\omega\)
of all \(c\) generators spans a line of weight \(cN\) in \(H\).

The ordinary lift of \(X\) has dimension \(ch(b+1)\), so its signed
norm vanishes above that degree. At level one,
\(Y_b\otimes\psi=Y_{p-2-b}\), so \(X\otimes\psi\) has an ordinary
lift of dimension \(ch(p-1-b)\). Tensoring by the odd line exchanges
the unsigned and signed norms, up to a line twist. Thus the unsigned
norm on \(X\) vanishes above \(ch(p-1-b)\), giving the bound
\[
          \text{tensor degree in }Q(X)
          \ \leq\ ch(b+1)+ch(p-1-b)=cN .
\]
Thus multiplication by \(\omega\) annihilates every positive weight.
There could still be another generator in a smaller weight whose
product with \(\omega\) is zero. To test for such generators, take
the quotient \(\pi:H\to H/(H_N)\) by all the lines already found.
It suffices to prove that this quotient is concentrated in weight
zero. Since the lines are primitive, \(\pi\) is a Hopf quotient.
We can therefore apply \(\pi\) to just the second factor of the
coproduct and retain the top product in the first. Under the coaction
\(\rho=(1\otimes\pi)\Delta\) we have \(\omega\mapsto\omega\otimes1\).
For \(y\) of weight \(w>0\) this gives
\[
    0=\rho(\omega y)=(\omega\otimes1)\rho(y)=\omega\otimes\pi(y).
\]
In \(\Delta y\), multiplication by \(\omega\) kills each summand
of positive weight in the first factor. The term of first weight
zero is \(1\otimes y\), giving the last equality. In terms of
objects the last expression is the inclusion of the \(\omega\)-line tensored with
\(\pi|_{H_w}\). Since this line is invertible, \(\pi|_{H_w}=0\).
It follows by induction on weight that \(H_N\) generates \(H\).
This proves the exterior algebra assertion for \(X_{b,t}\).

Every indecomposable projective in \(\C_m\) is the image of a
\(T(a)\) with \(h-1\leq a\leq N-2\)
\cite[Theorem~4.5(ii)]{BEO}. Write
\(a=h(b+1)-1+t\), where \(0\leq b\leq p-2\) and \(0\leq t\leq h-1\).
The highest tilting summand of the ordinary lift of \(X_{b,t}\) is
\(T(a)\), with multiplicity one. Thus an arbitrary projective \(X\)
is a retract of a finite direct sum of the \(X_{b,t}\). For the sum,
\eqref{eq:exponential} and K\"unneth give the exterior algebra just
computed. The idempotent defining the retract acts on that algebra
and preserves weight and homological degree. Its action on weight
\(N\) determines it on the whole algebra. Splitting the idempotent
on each space of generators exhibits its image as the exterior
algebra on the image in weight \(N\).

Finally, take chain homology first in the bar complex of \(Q(X)\).
For one exterior generator of degree \(j\), all multiplication faces
in the reduced bar complex of the homology algebra vanish. Dualizing
gives a polynomial generator of degree \(j+1\) and coefficient
\((\psi^{j+1})^*=\psi^{j+1}\). For several generators the same
description follows by K\"unneth. At weight \(aN\), the resulting
bar cohomology occurs entirely in length \(a\). Thus all higher
differentials vanish, and the single filtration degree in each weight
also determines the products in the abutment. This gives the asserted
description of \(\HH^\bullet(Q(X),\one)\).
\end{proof}

\section{Cohomology classes for the finite linear subgroup}\label{sec:classes}

Let \(X\) be projective in \(\C_m\), \(m\geq2\), and put \(B=\Dist K_X\).
We have two algebra maps
\[
                     B\longrightarrow Q_B\longrightarrow\one .
\]
We use the first map to restrict classes from \(Q_B\) to \(B\).
The advantage of adjoining the letters \(sx\) is that all primitive
generators of \(B\) become boundaries. Thus \(H_0(Q_B)=\one\).
When we coinduce a \(B\)-module to \(Q_B\), its cohomology objects
have trivial action for this reason. This is how a calculation with
unit coefficients will give classes that work for all \(B\)-modules.
There is a related use of Nichols algebras in the finite-generation
theorem of Mastnak, Pevtsova, Schauenburg and Witherspoon for a class
of pointed Hopf algebras. They construct permanent cycles for the
spectral sequence of a filtered Hopf algebra \cite[\S6]{MPSW}.
Here the filtration is on \(Q_B\), and permanence follows from the
parity of the generators in Theorem~\ref{thm:calculation}.

\begin{proposition}\label{prop:operators}
There are finitely many morphisms
\(u_i:\one\to\HH^{d_i}(Q_B,\one)\) of positive even degrees such that,
for every finite \(B\)-module \(M\), the restrictions of the \(u_i\)
make \(\HH^\bullet(B,M)\) finite over \(k[u_i]\).
\end{proposition}

Here finiteness of a graded object \(T\) over an ordinary graded
algebra \(S\) means that there is an epimorphism \(S\otimes L\to T\)
for a finite graded object \(L\) of \(\C_m\). We will use that, if
\(S\) is noetherian, every \(S\)-submodule of such a \(T\) is finite.
Indeed, for a projective generator \(D\), \(\Hom(D,T)\) is a finite
\(S\)-module. Applying \(\Hom(D,-)\) to a submodule \(T'\subseteq T\)
gives an \(S\)-submodule of \(\Hom(D,T)\). A finite list of homogeneous
generators for \(\Hom(D,T')\) gives an epimorphism to \(T'\) from
finitely many shifts of \(S\otimes D\), since \(D\) is a generator.

\begin{proof}
The filtration by total tensor degree on \(Q_B\) induces a filtration
on its normalized bar cochains, as in May's spectral sequence
\cite{May}.
Tensor products and duality are exact, so the associated graded
cochains are those of \(Q(E)\) by Lemma~\ref{lem:envelope}, where
\(E=X\otimes X^*\) is projective. Each bar position contributes at
least one to total cohomological degree. Thus only finitely many
lengths occur in any degree, and the filtration in each such
length is finite. The spectral sequence converges.

By Theorem~\ref{thm:calculation}, every term of total degree \(d\)
on the \(E_1\)-page is a sum of copies of \(\psi^d\). A differential
has target of total degree \(d+1\). Since
\(\Hom_{\C_m}(\psi^d,\psi^{d+1})=0\), all differentials vanish,
successively on every page. Each degree in the abutment now has a
filtration by objects of \(\C_1\). Since \(\C_1\) is semisimple and
closed under extensions in \(\C_m\), this filtration splits as a
filtration of objects.

Choose lifts of the even polynomial generators on the \(E_1\)-page
and of the squares of the odd generators. Their coefficient lines are
trivial and the filtration splits, so the lifts give the morphisms
\(u_i:\one\to\HH^{d_i}(Q_B,\one)\). Their cup products commute by
cocommutativity of \(Q_B\).
In the associated graded algebra every monomial is a product of their
symbols and a monomial in distinct odd generators. There are finitely
many of the latter. Lift each with its coefficient line. Subtracting
these products from a given element and proceeding through the finite
filtration in its degree gives finite generation of
\(\HH^\bullet(Q_B,\one)\) over \(k[u_i]\).

For a \(B\)-module \(M\), set \(J(M)=\underline{\Hom}_B(Q_B,M)\).
The terms of \(Q_B\) are internally free over \(B\), and \(Q_B\)
is bounded. Hence \(J(M)\) computes derived coinduction, and adjunction
gives
\[
               \HH^\bullet(Q_B,J(M))\cong\HH^\bullet(B,M).
\]
The action on the right is through restriction from \(Q_B\).
Equivalently, one obtains the isomorphism by tensoring the relative
bar resolution with an ambient projective and using ordinary adjunction.

The complex \(J(M)\) is bounded with finite terms. In its tower of
cohomological truncations, a successive quotient is a shift of one
cohomology object \(L\). The \(Q_B\)-action on \(L\) factors through
\(H_0(Q_B)=\one\), since \(B\) is generated by its primitives. For a
trivial-action object \(L\), the bar complex gives
\(\HH^\bullet(Q_B,L)=\HH^\bullet(Q_B,\one)\otimes L\).
Each such module is finite over \(k[u_i]\). The long exact sequences
of the truncations and noetherianity give the same conclusion for
\(J(M)\). The displayed adjunction proves the proposition.
\end{proof}

\section{Restriction and lifting to ordinary cohomology}\label{sec:scalar}

\subsection{Restriction to the original level}
Let \(G\) have nilpotent coordinate augmentation ideal in \(\C_n\),
and write \(A=\Dist G\). Choose a closed embedding \(iG\hookrightarrow
K_X\) at level \(m\) as in Corollary~\ref{cor:embed}. It induces a
Hopf algebra map \(iA\to B\) and, by Lemma~\ref{lem:envelope}, a
map \(Q_{iA}\to Q_B\). Since the inclusion \(i:\C_n\to\C_m\) is
exact and symmetric monoidal, it preserves primitives, norm images
and differentials. We have \(Q_{iA}=iQ_A\). The same observation
applies to the relative bar complexes and their cup products. Thus
\[
 \HH^d(Q_{iA},\one)=i\HH^d(Q_A,\one),\qquad
 \HH^d(iA,iM)=i\HH^d(A,M).
\]
Restrict each \(u_i\) of Proposition~\ref{prop:operators} to \(Q_{iA}\).
By fullness it is the image of a morphism
\(x_i:\one\to\HH^{d_i}(Q_A,\one)\).

We claim that the restrictions of the \(x_i\) to \(A\) make
\(\HH^\bullet(A,M)\) finite over \(k[x_i]\) for every finite \(M\).
First, coinduction from \(iG\) to \(K_X\) is exact on finite objects.
Indeed, an \(iG\)-module embeds in a cofree \(iG\)-module. The latter
is a quotient of the restriction of a cofree \(K_X\)-module, since
\(\mathcal O(K_X)\to\mathcal O(iG)\) is surjective. Thus restriction
is a dominant tensor functor between finite tensor categories. It
preserves projectives, so its right adjoint is exact
\cite[Theorem~6.1.16]{EGNO}. The internal Eckmann--Shapiro isomorphism gives
\[
      \HH^\bullet(iA,iM)
      \cong\HH^\bullet\bigl(B,\operatorname{Coind}_{iA}^B(iM)\bigr).
\]
For the internal isomorphism, apply \(\Hom(D,-)\) for each ambient
projective \(D\). The relative free bar resolution tensored with \(D\)
is an ordinary projective resolution of \(D\) with trivial action.
Ordinary derived adjunction gives the claimed isomorphism, naturally
in \(D\) and compatibly with restriction and cup products.

By Proposition~\ref{prop:operators}, the right side is generated in
degrees at most some \(b=b(M)\). The multiplication map
\[
 k[x_i]\otimes\bigoplus_{d\leq b}\HH^d(A,M)
                 \longrightarrow\HH^\bullet(A,M)
\]
is therefore surjective after applying \(i\). Exact faithfulness
reflects surjectivity in each degree, proving the claim.

\subsection{Lifting a power of an internal class}
For an augmented differential graded Hopf algebra \(C\) in \(\C_n\)
there is an edge map
\[
 \Ext_C^d(\one,\one)\longrightarrow
             \Hom_{\C_n}(\one,\HH^d(C,\one)).
\]
On the left we take morphisms \(\one\to\one[d]\) in the derived
category of \(C\)-modules. On the right we take morphisms from
\(\one\) in \(\C_n\). For finite generation it suffices to lift a
power of each of our finitely many even classes. Indeed, the algebra
they generate is finite over the subalgebra of their \(q\)-th powers
for any \(q\geq1\). A projective \(P\) mapping onto \(\one\) lets us
pull such a class back to an extension with source \(P\). To return to
the unit, we use a symmetric power of \(P\) in which the map onto
\(\one\) splits. This accounts for the exponent in the next lemma.

\begin{lemma}\label{lem:scalar}
Let \(C\) be a bounded connective cocommutative differential graded
Hopf algebra in \(\C_n\). Let \(x:\one\to\HH^d(C,\one)\) with \(d\)
even, and put \(q=p^{n-1}\). Then \(x^q\) belongs to the image of
\(\Ext_C^{qd}(\one,\one)\) under the edge map.
\end{lemma}
\begin{proof}
Choose a projective \(P\), an epimorphism \(\pi:P\to\one\), and a
section \(\sigma:\one\to\Sym^q P\) of \(\Sym^q\pi\). At level one
we take \(P=\one\). For \(n>1\), take \(P\) to be the tensor square
of the \((n-1)\)-st Steinberg object and \(\pi\) its evaluation.
The required section is \cite[Corollary~3.2.3]{GR}.

Give \(P\) the trivial \(C\)-action. Applying \(\Hom(P,-)\) to
internal cohomology computes \(\Ext_C^\bullet(P,\one)\) by the
relative bar resolution and projectivity of \(P\). Thus \(x\pi\)
is represented by a derived morphism \(f:P\to\one[d]\). Represent
\(f\) by a roof of bounded-above cochain complexes and tensor the
roof with itself \(q\) times. Tensor product is exact, so the left
arrow remains a quasi-isomorphism. The permutations of the factors
commute with the diagonal \(C\)-action by cocommutativity. Since \(d\)
is even, \(S_q\) acts trivially on the shifted target \(\one[qd]\).

Write \((-)_{hS_q}\) for derived coinvariants, computed with a free
group resolution. Their augmentation
\((P^{\otimes q})_{hS_q}\to\Sym^qP\) is a quasi-isomorphism. Indeed,
for every projective \(D\in\C_n\), the module \(\Hom(D,P^{\otimes q})\)
is projective over \(kS_q\) by Lemma~\ref{lem:powers} since \(q<p^n\).
For \(q=1\) the assertion is immediate. Taking derived coinvariants
of the tensor power of \(f\) and augmenting at the target now gives
the composite in the derived category
\[
 \one\xrightarrow{\sigma}\Sym^qP
 \xleftarrow{\sim}(P^{\otimes q})_{hS_q}
 \xrightarrow{(f^{\otimes q})_{hS_q}}
       (\one^{\otimes q})_{hS_q}[qd]\longrightarrow\one[qd].
\]
Before composing with \(\sigma\), pull the edge back along the
quotient \(P^{\otimes q}\to\Sym^qP\). It is the edge of the tensor
cup power of \(f\), namely \(x^q\pi^{\otimes q}\). Since this quotient
is an epimorphism, the edge on \(\Sym^qP\) equals \(x^q\Sym^q\pi\).
Composing with \(\sigma\) gives \(x^q\).
\end{proof}

\subsection{Cohomology of the connected group}
Apply Lemma~\ref{lem:scalar} with \(C=Q_A\) to the \(x_i\), then
restrict the resulting extensions along \(A\to Q_A\). Denote the
classes in \(\Ext_A^\bullet(\one,\one)\) by \(z_i\). Their internal
edges act on \(\HH^\bullet(A,M)\) by the \(q\)-th powers of the
restrictions of the \(x_i\). This module is finite over the algebra
of those powers, since in a monomial in the \(x_i\) one may reduce
each exponent modulo \(q\).

It remains to pass from internal cohomology to \(H^\bullet(G,M)\).
Taking internal invariants and then applying derived
\(\Hom_{\C_n}(\one,-)\) gives the Grothendieck spectral sequence
\begin{equation}\label{eq:ambient}
 E_2^{a,b}=\Ext^a_{\C_n}\bigl(\one,\HH^b(A,M)\bigr)
                 \ \Longrightarrow\ H^{a+b}(G,M).
\end{equation}
One obtains the same spectral sequence by applying derived ambient
Hom to the relative bar cochains. Both constructions give the cup
actions.

We record the finiteness argument for its second page. Let \(R\) be
a noetherian even ring of scalar cohomology classes in a finite tensor
category, and suppose that \(\Ext^\bullet(\one,L)\) is finite over
\(R\) for all finite \(L\). Let \(S\) be an ordinary finitely generated
commutative algebra in even degrees. If a graded object \(T\) is finite
over \(S\), then \(\Ext^\bullet(\one,T)\) is finite over \(R\otimes S\).
Indeed, present the finite abelian category as the category of finite
modules over a finite-dimensional algebra. Its radical defines a finite
\(S\)-stable filtration of \(T\) in the ind-category. Each layer is a
sum of \(L\otimes V_L\) for finitely many simples \(L\), with each
multiplicity space \(V_L\) finite over \(S\) by noetherianity. A
resolution by finite projectives computes the cohomology of this
summand as \(\Ext^\bullet(\one,L)\otimes V_L\). The long exact
sequences of the filtration give the assertion in both gradings.

Take \(R=\Ext^{\mathrm{ev}}_{\C_n}(\one,\one)\) and \(S=k[z_i]\).
Benson and Etingof give the required finiteness over \(R\)
\cite[Theorem~1.4]{BE}. Thus \(E_2\) in \eqref{eq:ambient} is finite
over \(R\otimes S\). The classes from \(R\) act by giving ambient
extensions the trivial group action. The classes \(z_i\) act by the
extensions just constructed, so their edges are permanent. The
noetherian spectral sequence lemma of Friedlander and Suslin
\cite[Lemma~1.6]{FS} gives finiteness in the abutment over \(R\otimes S\).
Taking \(M=\one\) proves that \(H(G,\one)\) is a finitely generated
algebra. For general \(M\) the action factors through \(H(G,\one)\),
so \(H^\bullet(G,M)\) is finite over it. This proves Theorem A when the coordinate augmentation
ideal is nilpotent.

The classes \(z_i\) all come from \(Q_A\) at level \(n\). Their
restrictions work simultaneously for the closed subgroups of \(G\),
by exact coinduction and the Eckmann--Shapiro lemma. In particular, quotienting
the even cohomology ring of each such subgroup by the positive-degree
restrictions and the positive-degree classes from \(\C_n\) leaves a finite-dimensional
algebra. Their common zero locus in the homogeneous prime spectrum is
therefore the graded origin.

\section{Finite group schemes and finite symmetric tensor categories}\label{sec:finish}

\subsection{The component group}
Let \(G\) be any finite group scheme in \(\C_n\). By the
finite-component decomposition of Coulembier and Sherman
\cite[Example~3.17]{CS}, \(G=G^\circ\rtimes F\), where \(F\) is an
ordinary finite group and \(G^\circ\) is infinitesimal. Their result
applies by maximal nilpotence and geometric reductivity of \(\C_n\)
\cite{CFNO,GR}. In particular, the coordinate augmentation ideal of
\(G^\circ\) is nilpotent. Indeed, the quotient of a finite commutative
algebra by its greatest nilpotent ideal is a product of simple algebras.
In an incompressible category the only simple commutative algebra is
\(\one\) \cite[Propositions~6.12, 8.13, Theorem~7.1 and Example~B.4]{CSZ}.
For the identity component the quotient has just one factor, so the
augmentation ideal coincides with this nilpotent ideal.

\begin{proof}[Completion of the proof of Theorem A]
Put \(\D=\Rep_{\C_n}G^\circ\). Conjugation by \(F\) acts on \(\D\),
and \(\Rep_{\C_n}G\) is the category \(\D^F\) of \(F\)-equivariant
objects. If \(p\) divides \(|F|\), taking \(F\)-invariants need not
be exact. We will use even classes of \(\D^F\) whose restrictions
make \(H^\bullet(\D,M)=\Ext^\bullet_\D(\one,M)\) finite for every
finite \(M\).

For an even class \(v:\one\to\one[d]\) in \(D^b(\D)\), consider the
product of its translates \(\prod_{g\in F}g v\). This product is
the restriction of a class in degree \(d|F|\) in \(\D^F\). Indeed,
take a roof representing \(v\) and tensor its \(F\)-translates over
all \(g\in F\). Permutation of the factors gives the equivariance.
The left arrow is still a quasi-isomorphism by exactness of tensor
product. Since \(d\) is even, the shifted target carries the trivial
equivariance. Forgetting the equivariance gives the claimed product.
This is tensor induction as in the Evens norm \cite{Evens}.

Write \(A=\Ext^{\mathrm{ev}}_\D(\one,\one)\). By the connected case
\(A\) is a finitely generated connected graded commutative algebra.
We choose finitely many orbit products over which \(A\) is finite.
Suppose the products chosen so far generate an ideal \(J\) such that
\(A/J\) has positive dimension. Consider the positive-dimensional
minimal primes of \(A/J\), viewed as primes of \(A\), and their
\(F\)-translates. For each such prime choose a homogeneous element of
positive degree outside it. Taking powers to a common degree gives
a graded piece of \(A\) in which every one of these primes cuts out
a proper subspace. Since \(k\) is infinite, we may choose \(v\) in
this piece outside their union. Then \(\prod_{g\in F}gv\) avoids
every positive-dimensional minimal prime of \(J\), so adjoining it
lowers the dimension of the quotient. After finitely many choices we
obtain a finite-dimensional quotient. Induction on degree now shows
that \(A\) is finite over the algebra \(S\) of the chosen products.
Graded commutativity and finite generation also give finiteness of
\(\Ext^\bullet_\D(\one,\one)\) over \(A\). Thus \(H^\bullet(\D,M)\)
is finite over \(S\) for each finite \(M\).

For \(M\in\D^F\) the Lyndon--Hochschild--Serre spectral sequence for
\(G^\circ\rtimes F\) takes the form
\[
      H^a(F,H^b(\D,M))\ \Longrightarrow\ H^{a+b}(\D^F,M).
\]
Indeed the forgetful functor \(\D^F\to\D\) has an exact left adjoint
given by the sum of translates. The functor of internal invariants
\(\D^F\to\Rep_k F\), \(M\mapsto\Hom_\D(\one,M)\), also has an
exact left adjoint \(W\mapsto W\otimes\one\). Taking derived
invariants for the composite gives the displayed sequence. Finite
generation of the cohomology ring of a finite group is due to Venkov
and Evens, and, for \(p\)-groups, to Golod \cite{Venkov,EvensFG,Golod}.
Evens's theorem with coefficients \cite[Theorem~8.1]{EvensFG} and
the radical filtration argument following \eqref{eq:ambient}, applied
in \(\Rep_k F\), give finiteness
of its second page over \(H^{\mathrm{ev}}(F,k)\otimes S\). The
chosen generators of \(S\) lift by tensor induction. The ordinary
group classes inflate to \(G\). Restriction along the section
\(F\to G\), followed by augmentation on the ambient factor in the
K\"unneth formula, is a left inverse to inflation. These classes
therefore survive as well. Applying \cite[Lemma~1.6]{FS} gives the
claimed finiteness for \(G\), first for \(M=\one\) and then for
every finite \(M\).
\end{proof}

\subsection{Relative Tannaka reconstruction}
\begin{proof}[Proof of Corollary B]
Let \(\D\) be a finite symmetric tensor category over \(k\). By
Coulembier and Flake \cite[Theorem~B]{CF} there is a symmetric tensor
functor \(\omega:\D\to\C_n\) for some \(n\). To obtain a functor with
a section over \(\C_n\), consider
\[
 T:\D\boxtimes\C_n\longrightarrow\C_n,\qquad
 T(X\boxtimes Y)=\omega(X)\otimes Y .
\]
This is an exact faithful symmetric monoidal \(\C_n\)-module functor
with tensor section \(Y\mapsto\one\boxtimes Y\). We use relative
Tannaka reconstruction in the form for a functor with a monoidal
section due to Lentner and Mombelli
\cite[Theorems~6.7, 6.11, 6.17]{LM}. In the symmetric setting see
also Deligne's formulation using the fundamental group
\cite[Th\'eor\`eme~8.17]{Deligne}. The symmetry makes the reconstructed
coordinate Hopf algebra commutative. Thus \(\D\boxtimes\C_n\) is
the representation category of a finite group scheme in \(\C_n\),
and Theorem A applies.

Write \(R_\mathcal A=\Ext^\bullet_{\mathcal A}(\one,\one)\). The
K\"unneth formula identifies the ring and the cohomology of
\(M\boxtimes\one\), respectively, with
\[
 R_\D\otimes R_{\C_n},\qquad
 \Ext^\bullet_\D(\one,M)\otimes R_{\C_n}.
\]
Tensoring over \(R_{\C_n}\) with its augmentation \(k\) preserves
finite generation of the algebra and of the module over it. This
gives both conclusions for \(\D\).
\end{proof}

\end{document}